\input{glyphtounicode}\pdfgentounicode=1   
\documentclass[aps,onecolumn,11pt,nofootinbib,floatfix,amsmath,amssymb]{revtex4-2}
\usepackage[T1]{fontenc}
\usepackage{lmodern}   
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,bm,braket,booktabs}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\newcommand{\id}{\openone}   
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\rhob}{\bar\rho}
\newcommand{\V}{\mathrm{V}}
\renewcommand{\H}{\mathrm{H}}
\newcommand{\D}{\mathrm{D}}
\newcommand{\A}{\mathrm{A}}

\begin{document}

\title{Objective and subjective probability in quantum mechanics:\\
biased and unbiased prior information about a preparation}

\author{Farzad Qassemi}
\affiliation{AIQTECH INC, Toronto, ON, Canada}

\date{December 22, 2026}

\begin{abstract}
Whether quantum probabilities are objective properties of the system or subjective degrees of
belief is an old question. A single experiment involves both kinds, and they are easily mixed up.
A tempting step is to set the prior probabilities of the measurement outcomes by indifference,
for example taking them to be equal. This looks harmless, particularly when the experimenter's
information is symmetric among the candidate states, but for some such sets it gives posterior
probabilities that do not sum to one. In this pedagogical note we collect the known results that
resolve the difficulty. The prior probability of an outcome is the Born rule applied to the
experimenter's averaged density matrix, so it must be derived rather than assumed. Prior
information, biased or unbiased, does not change the result of the experiment, but it changes
what the experimenter concludes from that result. The averaged density matrix is enough to
predict any measurement on the system. It is not enough to infer the preparation: that requires
the set of candidate states and their weights, and how much the outcome reveals depends on how
nearly orthogonal the candidates are.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

Two kinds of probability appear in a quantum experiment. Once a preparation is fixed, the Born
rule gives the probabilities of the outcomes of any measurement. On a frequency or propensity
reading these probabilities do not depend on anyone's knowledge, so they are
objective~\cite{Ballentine_2007}. An experimenter, however, often does not know which preparation
was used. The probability they assign to each possibility depends on their information and is
updated as data arrive. This probability is subjective and is handled by Bayesian
inference~\cite{Jaynes_2003}. Whether Born probabilities are themselves subjective is a separate
and disputed question~\cite{Caves_2002,Fuchs_2014,Ballentine_2007}. Nothing here depends on its
answer.

Ballentine illustrated the two kinds of probability with a photon prepared in vertical
polarization and handed to observers who are told different things about the
preparation~\cite{Ballentine_2007}. In his Bayesian calculation the prior probability of each of
the two outcomes of a polarization measurement is set to $1/2$~\cite{Ballentine_2007}. For his
example this is correct. A reader who carries the same step over to another set of candidate
states can obtain ``posterior probabilities'' that sum to $3/2$ (Sec.~\ref{sec:examples}). This paper grew out of
correspondence between the author and L.~E.~Ballentine about this example.

This note is pedagogical. It brings together known results that clarify
the example: Bayesian retrodiction from biased and unbiased sources~\cite{Barnett_2000}, Jaynes's
requirement that indifference rest on a symmetry~\cite{Jaynes_1968}, the split of uncertainty
into an irreducible and a reducible part~\cite{Cover_2005,H_llermeier_2021}, the representation
of an unknown preparation that is used repeatedly~\cite{Caves_2002b}, and the locking of
classical information in quantum states~\cite{DiVincenzo_2004}. Its main point is this. Prior
information does not change what the experiment yields, which is fixed by the actual preparation.
It changes what the experimenter concludes from the result. Two tasks must be kept apart.
Predicting a measurement on the system requires only the experimenter's averaged density matrix.
Inferring the preparation requires the candidate states and their weights, and how much the
result can reveal depends on the overlap of the candidates.

\section{Two kinds of probability}
\label{sec:framework}

An experimenter's background information $C$ specifies a set of candidate preparations, given by
density matrices $\rho_k$ on a $d$-dimensional Hilbert space, with prior probabilities
$p_k=P(k\,|\,C)$. We call $\{p_k,\rho_k\}$ the experimenter's \emph{ensemble}. A measurement with
positive operators $E_y$, $\sum_yE_y=\id$, is then performed. The likelihoods follow from the Born
rule,
\begin{equation}
  P(y\,|\,k,C)=\tr(\rho_kE_y).
  \label{eq:born}
\end{equation}
Every experimenter who considers the candidate $\rho_k$ obtains the same likelihoods. The
experimenters' weights $p_k$ differ, because each $p_k$ expresses what that experimenter's $C$
says about the preparation.

After observing $y$, the experimenter updates the weights by Bayes'
theorem~\cite{Ballentine_2007},
\begin{equation}
  P(k\,|\,y,C)=\frac{P(y\,|\,k,C)\,p_k}{P(y\,|\,C)}.
  \label{eq:bayes}
\end{equation}
This is an inference about a past preparation from a present result, or
retrodiction~\cite{Barnett_2000}. The denominator, the prior probability of the outcome, is not an
independent input. The sum rule and Eq.~\eqref{eq:born} fix it~\cite{Barnett_2000}:
\begin{equation}
  P(y\,|\,C)=\sum_kp_k\tr(\rho_kE_y)=\tr(\rhob_CE_y),
  \label{eq:outcome-prior}
\end{equation}
where $\rhob_C=\sum_kp_k\rho_k$ is the experimenter's averaged density matrix, Ballentine's
\emph{subjective density matrix}~\cite{Ballentine_2007}. The outcome prior is therefore the Born
rule applied to $\rhob_C$. Substituting Eq.~\eqref{eq:outcome-prior} into
Eq.~\eqref{eq:bayes} gives~\cite{Barnett_2000}
\begin{equation}
  P(k\,|\,y,C)=\frac{p_k\tr(\rho_kE_y)}{\sum_jp_j\tr(\rho_jE_y)},
  \label{eq:bayes-norm}
\end{equation}
which requires only the weights and the likelihoods. Any value of $P(y\,|\,C)$ chosen on other
grounds either agrees with Eq.~\eqref{eq:outcome-prior} or gives ``posteriors'' that do not sum to
one.

\section{Biased and unbiased prior information}
\label{sec:indifference}

\subsection{Two kinds of indifference}

The principle of indifference assigns equal probabilities to alternatives that the available
information does not discriminate~\cite{Jaynes_1968}. Here there are two sets of alternatives, so
prior information can be unbiased in two senses. It is unbiased \emph{about the preparations} if
all $p_k$ are equal. It is unbiased \emph{about the outcomes} of a measurement in a basis
$\{\ket{y}\}_{y=1}^d$ if $P(y\,|\,C)=1/d$ for every $y$. By Eq.~\eqref{eq:outcome-prior} this
holds exactly when $\langle y|\rhob_C|y\rangle=1/d$ for all $y$. It holds for every basis only if
$\rhob_C=\id/d$, since in the eigenbasis of $\rhob_C$ the diagonal elements are its eigenvalues.
Barnett, Pegg and Jeffers call such a source \emph{unbiased}, and every outcome prior is then
$\tr(E_y)/d$~\cite{Barnett_2000}. Having no prior information about the source leads to an
unbiased source~\cite{Barnett_2000}, but the converse fails: Alice and Bob below are unbiased
sources with different information.

Neither kind of indifference implies the other (Sec.~\ref{sec:examples}). Suppose one sets
$P(y\,|\,C)=1/d$ although the information is not unbiased about the outcomes. The numbers given by
Eq.~\eqref{eq:bayes} then sum to
\begin{equation}
  \sum_k\frac{P(y\,|\,k,C)\,p_k}{1/d}=d\,\langle y|\rhob_C|y\rangle\neq1.
  \label{eq:naive-sum}
\end{equation}

Jaynes required that indifference follow from a symmetry of the
information~\cite{Jaynes_1968}. In the quantum case the symmetry must act on the ensemble and the
measurement together. Suppose a group of unitaries maps the ensemble onto itself, exchanging only
candidates of equal weight, and permutes the measurement basis transitively. Each group element
then commutes with $\rhob_C$, and all outcomes have the same prior probability.

\subsection{Examples}
\label{sec:examples}

We use Ballentine's example~\cite{Ballentine_2007}. A photon is prepared in vertical polarization
$\ket{\V}$ and measured in the basis $Z=\{\V,\H\}$ (vertical, horizontal). The states $\ket{\D}$
and $\ket{\A}$, linear polarization at $\pm45^\circ$, form the basis $X$. The bases $Z$ and $X$
are mutually unbiased, $|\langle z|x\rangle|^2=1/2$~\cite{Wootters_1989}. Three observers receive
different information:
\begin{itemize}
\item Alice: the state is $\V$ or $\H$, equally likely~\cite{Ballentine_2007};
\item Bob: the state is $\V$, $\H$, $\D$ or $\A$, equally likely~\cite{Ballentine_2007};
\item Charlie: the state is $\V$ or $\D$, equally likely.
\end{itemize}

\textit{Alice and Bob.} Both have $\rhob=\id/2$~\cite{Ballentine_2007}. Both are therefore
unbiased sources in the sense of Ref.~\cite{Barnett_2000}, and $P(\V\,|\,C)=1/2$ is correct.
The symmetry argument above confirms this: a $90^\circ$ rotation of the polarization exchanges
$\V$ and $\H$ and maps each ensemble onto itself. After the outcome $\V$, Alice is certain that
the state was $\V$. Bob's posterior is $(1/2,0,1/4,1/4)$ on $(\V,\H,\D,\A)$~\cite{Ballentine_2007}.

\textit{Charlie.} Charlie's information is unbiased about the preparations but biased about the
outcomes:
\begin{equation}
  \rhob_C=\tfrac12\bigl(\ket{\V}\!\bra{\V}+\ket{\D}\!\bra{\D}\bigr)
  =\begin{pmatrix}3/4&1/4\\1/4&1/4\end{pmatrix},
  \label{eq:rhoC}
\end{equation}
so $P(\V\,|\,C)=3/4$. Setting $P(\V\,|\,C)=1/2$, as for Bob, gives $1$ for $\V$ and $1/2$ for
$\D$. These sum to $3/2$, as Eq.~\eqref{eq:naive-sum} predicts. Equation~\eqref{eq:bayes-norm}
gives the correct posteriors, $2/3$ for $\V$ and $1/3$ for $\D$.

\textit{The converse.} Take the candidates $\ket{\V}$ with weight $1/3$ and linear polarization at
$60^\circ$ from the vertical, on the same side as $\D$, with weight $2/3$. This information is biased about the preparations. It is
nevertheless unbiased about $Z$, since $P(\V\,|\,C)=\tfrac13+\tfrac23\cos^260^\circ=\tfrac12$. It
is not unbiased about $X$, since $P(\D\,|\,C)=\tfrac12+\tfrac{\sqrt3}{6}$. Outcome indifference
thus depends on the measurement as well as on the information.

\textit{What the information changes.} In every case the photon is $\ket{\V}$, so a $Z$
measurement yields $\V$ with certainty. The observers' information does not change this, and
Charlie's outcome prior of $3/4$ is his forecast, not a property of the photon. The information
changes what each observer concludes from the same result. After the outcome $\V$, the
probability each assigns to the true preparation is $1$ for Alice, $2/3$ for Charlie and $1/2$
for Bob. Alice and Bob have the same $\rhob$ and the same outcome priors, yet reach different
conclusions~\cite{Ballentine_2007}.

\section{How much can be learned}
\label{sec:learning}

Section~\ref{sec:framework} uses four probability distributions: the objective likelihoods
$P(y\,|\,k,C)$, the subjective weights $p_k$, the outcome prior $P(y\,|\,C)$ and the posteriors
$P(k\,|\,y,C)$. Entropy puts all four on one scale. Write $H[q]=-\sum_iq_i\log_2q_i$ for the
uncertainty, in bits, of a distribution $q$. The chain rule of entropy then gives the
identity~\cite{Cover_2005}
\begin{align}
  \underbrace{H\bigl[P(y|C)\bigr]}_{\text{total}}
  &=\underbrace{\textstyle\sum_kp_k\,H\bigl[P(y|k,C)\bigr]}_{\text{objective}}\nonumber\\
  &+\underbrace{H\bigl[p_k\bigr]-\textstyle\sum_yP(y|C)\,H\bigl[P(k|y,C)\bigr]}_{\text{subjective}} .
  \label{eq:split}
\end{align}
Each term is the uncertainty of one distribution of Sec.~\ref{sec:framework}. The total is the
uncertainty of the outcome prior, Eq.~\eqref{eq:outcome-prior}. The objective part is the
uncertainty of the Born likelihoods, Eq.~\eqref{eq:born}, averaged over the candidates. It would
remain even if the preparation were known. The subjective part is the uncertainty of the weights
minus the average uncertainty of the posteriors, Eq.~\eqref{eq:bayes-norm}. It is exactly what
Bayes' theorem removes; information theory calls it the mutual information of preparation and
outcome~\cite{Cover_2005}. The same split separates irreducible (aleatoric) from reducible
(epistemic) uncertainty in machine learning~\cite{H_llermeier_2021}.

Both parts depend on the weights, so the labels do not mean that the objective part is
independent of $p_k$. They say where the uncertainty comes from. In the objective part the
weights only average the entropies $H[P(y|k,C)]$, and each of these is fixed by the Born rule for
one candidate, the same for every experimenter. The subjective part exists only because the
preparation is unknown. If the experimenter knew it, $p_k=\delta_{kk_0}$, the subjective part
would vanish and the total would equal the objective part, the Born uncertainty of $\rho_{k_0}$
alone. The total depends on the weights only through $\rhob_C$, but the split does not: two
ensembles with the same $\rhob_C$ can divide the same total differently, as Alice and Bob do
below. Once the ensemble is given, the likelihoods and the weights fix both parts, and neither
can be chosen independently.

The labels are relative to the set of candidates. ``Objective'' here means ``given the
candidate''. Suppose Bob's four candidates are grouped by basis into two, a $Z$ source and an $X$
source, each with the density matrix $\id/2$. The total is unchanged, but the objective part is
now $1$ bit and the subjective part $0$: the outcome says nothing about the basis. Only when the
candidates are pure states is the objective part free of any ignorance that a finer description
of the preparation could remove.

Equation~\eqref{eq:split} restates Sec.~\ref{sec:indifference}. The total is at most $\log_2d$,
with equality exactly when the information is unbiased about the outcomes. The subjective part
can exceed neither the total nor the uncertainty $H[p_k]$ of the weights. Biased information
lowers the first of these bounds, and overlap of the candidates keeps the subjective part below
it. Take Charlie and a $Z$ measurement.
His outcome prior $(3/4,1/4)$ has uncertainty $h(3/4)=0.811$ bit, where $h$ is the binary
entropy. The candidate $\V$ gives a certain outcome and $\D$ a random one, so the objective part
is $\tfrac12$ bit. Bayes' theorem gives the subjective part directly. Before the measurement the
weights carry $1$ bit. The outcome $\V$ (probability $3/4$) leaves the posteriors $(2/3,1/3)$, and
$\H$ identifies $\D$. The posteriors thus carry $\tfrac34h(2/3)=0.689$ bit on average, and the
subjective part is $0.311$ bit, so that $0.811=0.5+0.311$. Had Charlie assumed $P(\V\,|\,C)=1/2$,
his total would be $1$ bit. The measurement would then appear to remove $0.5$ bit of ignorance,
although Bayes' theorem removes only $0.311$ bit. This is the entropic form of the sum $3/2$:
the two sides of Eq.~\eqref{eq:split} no longer agree.

\begin{table}[t]
\caption{The examples of Sec.~\ref{sec:examples}, for the $Z$ measurement. $P(\V|C)$ is the
outcome prior and $P(\V|\V,C)$ the posterior probability of the true preparation after the outcome
$\V$. The last three columns give the terms of Eq.~\eqref{eq:split}, in bits. ``Total'' is the
observer's uncertainty about the outcome before the measurement. ``Obj.'' is the part that would
remain if the preparation were known: the Born uncertainty of each candidate, averaged with the
weights $p_k$ (here a candidate that is a $Z$ eigenstate contributes $0$, and $\D$ or $\A$
contributes $1$). ``Subj.'' is the rest, the information the outcome gives about the preparation.}
\label{tab:examples}
\begin{ruledtabular}
\begin{tabular}{lcccccc}
 & Candidates & $P(\V|C)$ & $P(\V|\V,C)$ & total & obj. & subj.\\
\hline
Alice   & $\V,\H$         & $1/2$ & $1$   & 1     & 0   & 1    \\
Bob     & $\V,\H,\D,\A$   & $1/2$ & $1/2$ & 1     & 0.5 & 0.5  \\
Charlie & $\V,\D$         & $3/4$ & $2/3$ & 0.811 & 0.5 & 0.311\\
\end{tabular}
\end{ruledtabular}
\end{table}

Table~\ref{tab:examples} lists all three observers. Alice and Bob have the same $\rhob$, hence the
same total, but split it differently. For Alice the $Z$ uncertainty is entirely subjective:
both her candidates are $Z$ eigenstates, so the objective part is $0$; her weights carry $1$ bit
and her posterior none. For Bob it is half subjective: two of his four candidates, $\D$ and $\A$,
give a random $Z$ outcome, so the objective part is $\tfrac12\cdot1=0.5$ bit; his weights carry
$2$ bits and his posterior $(1/2,0,1/4,1/4)$ carries $1.5$ bits, leaving $0.5$ bit. Charlie learns
least on average, $0.311$ bit: his bias lowers the total to $0.811$ bit, and his candidate $\D$,
which overlaps $\V$, adds $0.5$ bit of objective uncertainty. This puts Ballentine's
observation~\cite{Ballentine_2007} in numbers (Sec.~\ref{sec:implications}).

Two qualifications apply. First, the subjective part is an average over the outcomes that the
observer expects, whereas the outcome that occurs is always $\V$. For that outcome the probability
assigned to the true preparation rises from $1/2$ to $1$ for Alice, from $1/4$ to $1/2$ for Bob
and from $1/2$ to $2/3$ for Charlie, that is, by the factors $2$, $2$ and $4/3$. Bob ends less
certain than Charlie (Sec.~\ref{sec:examples}) only because he started with more candidates.
Second, the numbers refer to the $Z$ measurement, which need not be the most informative one.
For Charlie, the basis at $-22.5^\circ$ and $67.5^\circ$ from the vertical lies symmetrically
about his two candidates. It indicates the right candidate with probability
$\cos^2 22.5^\circ=0.854$ and gives $1-h(0.854)=0.399$ bit, more than the $0.311$ bit of $Z$.

No measurement can exceed the Holevo bound~\cite[Thm.~12.1]{Nielsen_2012}: the subjective part is at most
\begin{equation}
  \chi=S(\rhob_C)-\sum_kp_k\,S(\rho_k),\qquad S(\rho)=-\tr(\rho\log_2\rho).
  \label{eq:holevo}
\end{equation}
For pure candidates $\chi=S(\rhob_C)$, which the averaged density matrix alone fixes. It is $1$
bit for Alice and for Bob, and $h(0.854)=0.601$ bit for Charlie, whose $\rhob_C$ has the
eigenvalues $\cos^2 22.5^\circ$ and $\sin^2 22.5^\circ$. Alice's $Z$ measurement reaches the
bound. Bob cannot reach it: no measurement gives him more than $0.5$ bit~\cite{DiVincenzo_2004},
which $Z$ already provides. The averaged density matrix thus sets a ceiling on what can be
learned about the preparation, and the ensemble decides how much of it can be reached.

\section{Where quantum theory enters}
\label{sec:classical}

Much of the above is ordinary probability theory. Bayesian updating, the outcome prior obtained
from the sum rule, and the error behind the sum $3/2$ would be the same in any classical problem
with overlapping likelihoods. Quantum theory enters the examples through two facts.

\textit{Same averaged state, different knowledge.} A quantum density matrix has infinitely many
decompositions into pure states~\cite{Hughston_1993,Kirkpatrick_2006}. This is why Alice and Bob
can share $\rhob=\id/2$, although every candidate of each is a pure state, and yet learn different
things from the same outcome. The classical state space is a simplex, so a classical mixed state
has a unique decomposition into pure states~\cite{Bengtsson_2006}. Two classical experimenters
with the same averaged state can therefore hold different ensembles only if some of their
candidates are themselves mixed.

\textit{Candidates that cannot be told apart.} Non-orthogonal quantum states cannot be
distinguished with certainty by any measurement~\cite{Helstrom_1969,Barnett_2009}. Bob and
Charlie cannot identify the preparation whatever they measure.

\section{Philosophical and practical implications}
\label{sec:implications}

\textit{Philosophical.} Ballentine concluded that a subjective density matrix does not adequately
represent a state of knowledge, because observers with different knowledge can share
it~\cite{Ballentine_2007}. The examples show where it falls short and where it does not. For
predicting any measurement on the photon, $\rhob_C$ is complete, and Alice and Bob agree on every
such probability. They differ about the preparation, and $\rhob_C$ is an average over exactly
that variable. Equation~\eqref{eq:split} makes this quantitative: $\rhob_C$ fixes the total
uncertainty of every measurement, but only the ensemble fixes how much of it is ignorance that a
measurement can remove. The difference appears in the system itself once the same unknown
preparation is used $N$ times. The experimenter's state for the $N$ photons is
\begin{equation}
  \rhob_C^{(N)}=\sum_kp_k\,\rho_k^{\otimes N},
  \label{eq:definetti}
\end{equation}
the form that the quantum de Finetti theorem gives to an ``unknown quantum
state''~\cite{Caves_2002b}. For $N=2$ it already differs between Alice and Bob: after the outcome
$\V$ on the first photon, Alice predicts $\V$ for the second with certainty and Bob with
probability $3/4$~\cite{Ballentine_2007}.
A state of knowledge about a preparation is thus represented by the ensemble, or equivalently by
Eq.~\eqref{eq:definetti}, and the single-system $\rhob_C$ is its one-photon part. This holds
whether or not quantum states are regarded as states of
belief~\cite{Caves_2002,Fuchs_2014}. Finally, not knowing which outcome will occur does not
justify equal outcome probabilities. Indifference
belongs to the preparations, where the information lies, and must rest on a
symmetry~\cite{Jaynes_1968}. The outcome probabilities are then computed, not assumed.

\textit{Practical.} Ballentine remarked that quantum cryptography uses subjective probabilities
``because it is cryptography, not because it is quantum''~\cite{Ballentine_2007}. The four
candidates of our observer Bob are the signals of the 1984 key-distribution protocol of Bennett
and Brassard (BB84)~\cite{Bennett_2014}. (Our observers' names
follow Ref.~\cite{Ballentine_2007}, not the cryptographic convention.) A receiver who shares a
secret record of the bases with the sender has the information of our Alice and learns the bit
from each photon. An outsider who knows only the signal set has the information of our Bob. The
averaged state is the same, $\id/2$, but no measurement gives the outsider more than $1/2$ bit
about the signal, that is, about the pair of bit and basis~\cite{DiVincenzo_2004}. The difference is prior shared information, not the photon. Key
distribution without public announcement of bases relies on such a shared basis
record~\cite{Hwang_1998,Hwang_2003}, and quantum-locked key distribution relies on the locking
effect itself~\cite{DiVincenzo_2004,Lupo_2014}. The
statements concern one signal, before any public announcement of the bases, and an eavesdropper
with classical records only; a security
analysis must also include disturbance~\cite{Fuchs_1996} and quantum
memory~\cite{Berta_2010,Lupo_2014}.

\section{Conclusion}
\label{sec:conclusion}

In a quantum experiment, objective Born-rule likelihoods combine with the experimenter's
subjective weights over preparations. The prior probability of an outcome is the Born rule applied
to the averaged density matrix, so it is computed, not assumed. Prior information can be unbiased
about the preparations, about the outcomes, or both, and mistaking the first for the second gives
probabilities that do not sum to one. Prior information leaves the result of the experiment
unchanged and changes what the experimenter concludes from it. The averaged density matrix
suffices to predict measurements on the system, but inferring the preparation requires the
ensemble. How much the result teaches about the preparation depends on the weights and on the
overlap of the candidates.

\begin{acknowledgments}
The author thanks L.~E.~Ballentine for correspondence in 2008 on Ref.~\cite{Ballentine_2007},
from which this work grew.

\emph{AI disclosure statement.} During the preparation of this manuscript the author used
Claude (Anthropic), through Claude Code, in November and December 2026, to support the drafting
and revision of the text, the checking of the quoted equations against the cited sources, the
verification of the bibliography against Crossref, and the numerical check of the worked examples.
The author reviewed, validated and critically assessed all AI-assisted outputs and takes full
responsibility for the content of the manuscript.

\emph{Conflict of interest.} The author declares no conflict of interest.
\end{acknowledgments}

\bibliography{refs}

\end{document}